\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidable Rationality of Smooth Fano Varieties},
 pdfauthor={Sayed Barez},pdfsubject={Rationality, Fano complete intersections and computability}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aff}{\mathbb A}
\newcommand{\QQ}{\overline{\Q}}
\newcommand{\OOg}{\Z[i]}
\newcommand{\Pset}{\mathcal P}
\newcommand{\XX}{\mathcal X}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\cO}{\mathcal O}

\allowdisplaybreaks[2]
\title{Undecidable Rationality of\\Smooth Fano Varieties}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For each positive integer $I$ we construct a smooth projective family of Fano complete intersections of Picard rank two and index $I$ over an open subset of the affine line over $\mathbb Q$. Every complex fiber admits a dominant rational parametrization of every degree at least two. Deciding whether degree one occurs, given a single algebraic parameter, is complete for the computably enumerable sets. The same holds for stable rationality, retract rationality and universal $R$-triviality. A fixed reduction prime preserves the arithmetic test encoded by an elliptic isogeny. On the special fiber, differential forms on a purely inseparable cover force a chain of rational curves to meet the arithmetic locus over the original residue function field.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $X$ be a smooth projective complex variety of dimension $N$. Write
\[
 \mathcal D(X)=\{\deg(\varphi):\varphi\colon\PP^N\dashrightarrow X
                              \text{ is dominant}\}.
\]
Here degree means the degree of the induced extension of function
fields. Thus $1\in\mathcal D(X)$ precisely when $X$ is rational.
We ask whether this last degree can be detected algorithmically if
all higher degrees are already known to occur.

\begin{thm}\label{main}
Fix an integer $I\ge1$. There are a nonempty open $U\subset\Aff^1_{\Q}$
and a smooth projective family $\XX\to U$ of fixed dimension $N$ with
geometrically integral fibers $X_s$ satisfying the following properties.
\begin{enumerate}
\item Every complex fiber is a smooth Fano complete intersection in
$\PP^b\times\PP^m$ of Picard rank two and Fano index $I$. The
complex fibers are mutually diffeomorphic.
\item For every $s\in U(\C)$ one has $\{2,3,4,\ldots\}\subseteq
\mathcal D(X_s)$.
\item There is a computable map $e\mapsto s_e\in U(\QQ)$ such that
\begin{equation}\label{eq:halt}
 \begin{aligned}
 e\text{ halts}&\ \Longrightarrow\ X_{s_e}\text{ is rational},\\
 e\text{ does not halt}&\ \Longrightarrow\
                X_{s_e}\text{ is not universally }R\text{-trivial}.
 \end{aligned}
\end{equation}
\end{enumerate}
Consequently rationality, stable rationality, retract rationality and
universal $R$-triviality over $\C$ are each computably enumerable
complete under many-one reductions on the input $s\in U(\QQ)$.
\end{thm}

Here $e$ indexes a program run on empty input. The family, its dimension
and all bidegrees are fixed. An input is a minimal polynomial with
isolating data for one root. Its degree may grow.
For the selected parameters we obtain the exact alternative
\[
 \mathcal D(X_{s_e})=
 \begin{cases}
 \{1,2,3,\ldots\},&e\text{ halts},\\
 \{2,3,4,\ldots\},&e\text{ does not halt}.
 \end{cases}
\]
The ambient space has two projective factors. The construction gives
no small dimension bound or assertion for Picard rank one.

\subsection{Rationality and rational chains}

Over a field $K$, two rational points are $R$-equivalent if they are
joined by a finite chain of images of morphisms from $\PP^1_K$ with
$K$-rational marked parameters and junctions. Universal $R$-triviality
means that the set of points modulo this equivalence is a singleton
over every extension field. A variety is retract rational if a nonempty
open is a retract of an open in affine space. Stable rationality means
rationality after taking the product with some projective space.
In our setting the implications are
\begin{equation}\label{eq:ladder}
 \begin{gathered}
 \text{rational}\ \Longrightarrow\ \text{stably rational}\
       \Longrightarrow\ \text{retract rational}\\
       \Longrightarrow\ \text{universally }R\text{-trivial}.
 \end{gathered}
\end{equation}
For the middle implication restrict a birational chart on the product
to a general constant section of the projective factor and use projection
as the retraction. We give the rational-chain argument for the last
implication in Section~\ref{sec:chain}.

Poonen \cite[\S12.4]{poonen} records the decision problem for birational
equivalence. Rationality fixes the comparison variety to be projective
space. Truong \cite{truong} treats the problem with a bound on the
degree of the defining formulas. This degree differs from the field
degree in $\mathcal D(X)$.

Fiammengo and L\"uders \cite[Theorem~1.6]{fl} construct a smooth complex
sevenfold admitting unirational parametrizations of coprime degrees
and failing universal $R$-triviality. Cardoso \cite{cardoso} gives a
threefold with a decomposition of the diagonal and parametrization
degrees precisely the positive even integers. Theorem~\ref{main}
treats a single family in which the sole possible missing degree is
one. In particular the degrees two and three give an integral
decomposition of the diagonal on every fiber, as we recall in
Section~\ref{sec:fano}.

\subsection{The construction}

We choose a prime $q$ for reduction once. A different prime $p$,
encoded by an elliptic isogeny, carries the program input. In
Sections~\ref{sec:pell}--\ref{sec:prime} one projective system detects
the same prime in characteristic zero and in characteristic $q$.
Section~\ref{sec:aux} adjoins a genus-two curve to this system.
The curve contributes no point over the original field but supplies
points after rational substitutions of every degree at least two.

Sections~\ref{sec:equations} and~\ref{sec:fano} place the system in
a smooth Fano complete intersection. A solution yields a linear space
on its generic quadratic fiber, and projection gives a parametrization.
The converse uses a degeneration. In characteristic $q$, an
inseparable cover of a hypersurface carries differential forms whose
ratios determine the point of the hypersurface. The extra contribution
to the degree of these forms is what permits the anticanonical class of
the complex variety to remain ample. Sections~\ref{sec:rigid}--\ref{sec:model}
show that a rational chain must meet the projective system over a
specified function field. Section~\ref{sec:conclusion} recovers the
arithmetic witness by a valuation and proves the reduction.

\section{Defining the integers in the Gaussian integers}\label{sec:pell}

Fix a computable bijection $(e,j)\mapsto p(e,j)$ from $\N^2$, with
$0\in\N$, to the rational primes greater than five. Define
\[
 \Pset=\{p(e,j):\text{program }e\text{ halts on empty input}\}.
\]
There are infinitely many candidate primes for each $e$. By the
Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{poonen}, a fixed system of additions, multiplications
and integer constants over $\Z$ has solution set projecting onto
$\Pset$ in one distinguished coordinate $m$. Nonnegative unknowns
can be expressed by sums of four squares. To use this system for
elliptic endomorphisms we give an explicit existential definition of
$\Z$ in $\OOg$.

Call $(X,Y)$ admissible if there exist $A,B\in\OOg$ such that
\[
          X+Y\sqrt2=(A+B\sqrt2)^8,\qquad A^2-2B^2=1 .
\]
These are polynomial conditions on Gaussian integers by comparing
coefficients. In fact $X,Y$ are ordinary integers. The quotient of
the unit $A+B\sqrt2$ by its complex conjugate is an algebraic integer
all of whose conjugates have modulus one. By Kronecker's theorem it
is a root of unity. The roots of unity in
$\Q(i,\sqrt2)=\Q(\zeta_8)$ are the eighth roots, so the eighth power
of the unit is real. Comparing coefficients gives the assertion and
$X^2-2Y^2=1$.

\begin{lem}\label{pell}
For $z\in\OOg$ one has $z\in\Z$ if and only if there are admissible
pairs $(X,Y),(X',Y')$ and $a,b,c\in\OOg$ satisfying
\begin{equation}\label{eq:pell}
 3(2z^2+1)\mid Y,\qquad Ya=(2b+1)(3c+1),\qquad
 Y^3\mid Y'-2zXY .
\end{equation}
\end{lem}
\begin{proof}
The middle equality forces $Y\ne0$. The first condition gives
$|Y|>2|z|$, since $2z^2+1\ne0$ and
$3(2|z|^2-1)>2|z|$ for $|z|\ge1$. Taking imaginary parts in the
last condition yields $Y^2\mid 2X\operatorname{Im}z$ in $\Z$.
Since $\gcd(X,Y)=1$, we get $Y^2\mid 2\operatorname{Im}z$, and
the size bound forces $\operatorname{Im}z=0$.

Conversely let $z\in\Z$. The unit $3+2\sqrt2$ has finite order
modulo $3(2z^2+1)$ in the unit group of the finite quotient of
$\Z[\sqrt2]$. Take a positive power congruent to one, then take its
eighth power as $X+Y\sqrt2$. For the middle equation choose $2b+1$
equal to the odd part of $|Y|$ and $3c+1=2^{2l}$ with $2l$ at least
the exponent of two in $Y$. Their product is divisible by $Y$.
Take $(X+Y\sqrt2)^{2z}$ for the second admissible pair. For $z>0$
the coefficient of $\sqrt2$ is congruent modulo $Y^3$ to
$2zX^{2z-1}Y\equiv2zXY$, since $X^2\equiv1\bmod Y^2$.
For $z<0$ use the inverse $X-Y\sqrt2$, and for $z=0$ take $(1,0)$.
\end{proof}

Each divisibility condition introduces only a quotient variable.
Impose Lemma~\ref{pell} on the original integer variables. The resulting
fixed system over $\OOg$ has distinguished solution set exactly
$\Pset\subset\Z\subset\OOg$.

\section{Projective arithmetic in two characteristics}\label{sec:twist}

Let $k$ be an algebraically closed field of characteristic zero, or of prime
characteristic $q\equiv1\bmod4$, $q>5$. Write
\[
 E:y^2=g(x)=x^3-x,\qquad B_s:y^2=g_s(x)=x(x-1)(x-s)
\]
with $s\ne0,1,-2$. Choose $i\in k$ with $i^2=-1$. The automorphism
$(x,y)\mapsto(-x,iy)$ gives an action of $\OOg$ on $E$. In positive
characteristic the coefficient of $x^{q-1}$ in $(x^3-x)^{(q-1)/2}$
is, up to sign, $\binom{(q-1)/2}{(q-1)/4}$, nonzero modulo $q$.
By the Hasse invariant criterion, $E$ is ordinary. In either
characteristic the classification of elliptic endomorphism rings and
maximality of $\OOg$ in $\Q(i)$ now give
\begin{equation}\label{eq:ring}
                         \End_k(E)=\OOg .
\end{equation}
See \cite[Chaps.~III and V]{silver}. This endomorphism ring has
characteristic zero even when $k$ has characteristic $q$.

\subsection{Homomorphisms as points on twists}

Put $F=k(t_1,t_2,t_3)$. Write $P,Q,R$ for the three generic projections
of $E\times E\times B_s$. Its function field is
\[
      L=F\big(\sqrt{g(t_1)},\sqrt{g(t_2)},\sqrt{g_s(t_3)}\big).
\]
The radicands have independent square classes by their simple zeros
in separate variables, so $[L:F]=8$. Write $I_1=I_2=E$, $I_3=B_s$,
$(P_1,P_2,P_3)=(P,Q,R)$ and $g_E=g$, $g_{B_s}=g_s$. For a source
$I_j$ and a target $J\in\{E,B_s\}$ take the smooth projective twist
$g_{I_j}(t_j)y^2=g_J(x)$ over $F$. Multiplying $y$ by the corresponding
radical identifies it with $J$ over $L$. Its $F$-points then become
exactly the points
\[
              f(P_j)+T_0,\qquad f\in\Hom_k(I,J),\quad T_0\in J[2].
\]
Indeed, invariance under the two other changes of sign gives a point
over a purely transcendental extension of $k(I_j)$ in two variables.
A rational map from a projective line to an elliptic curve is constant,
also in positive characteristic, by L\"uroth's theorem after extending
constants. Applying this twice gives a point over $k(I_j)$. The resulting
map from $I_j$ extends by properness and is a homomorphism followed by
a translation. Oddness under inversion restricts the translation to
two-torsion. Conversely each such expression descends. Doubling now
represents exactly the values $2f(P_j)$, including the zero map.

\subsection{A conic for dependence}
The following test adapts an idea of Eisentr\"ager
\cite[\S\S2--4]{eis}. For $J=E,B_s$ put
\[
                H_J(V)=x_J(V+(0,0))+2 .
\]
This morphism to $\PP^1$ has value $2$ at the identity and has
simple zeros because $-2$ is not a branch value of the $x$-map.
For a homomorphism from the threefold to $J$, the function $H_J$
at its generic value is therefore finite and nonzero. This uses
surjectivity for a nonzero homomorphism and the value at the identity
for the zero homomorphism. For two such maps $M,N$ consider the conic
\begin{equation}\label{conic}
           H_{J_1}(M)u^2+H_{J_2}(N)v^2=w^2,\qquad [u:v:w]\in\PP^2(L).
\end{equation}
We use pairs for which $M$ is twice the sum of one projection onto
$J_1$ and a homomorphism from a second factor. The map $N$ uses the
same two factors. The third factor is unused in each test.

\begin{lem}\label{dep}
For these pairs the conic has an $L$-point exactly when the image of the pair has dimension at most one.
\end{lem}
\begin{proof}
For an image curve, the conic is defined over its function field and
has a point there by Tsen's theorem. For a point image use algebraic
closedness of $k$.

Suppose the joint image has dimension two. The inverse image under $M$
of a simple zero of $H_{J_1}$ is a disjoint union of translates of
graphs times the unused factor. It is reduced because doubling is
\'etale. Take the valuation along one component. The first coefficient
has valuation one. The restriction of $N$ to this component is a
translate of a nonzero elliptic isogeny on the free factor. Otherwise
$N$ would kill the identity component of the kernel of $M$, and the
joint image would have dimension at most one.

The second coefficient is thus a unit with nonsquare residue. Its
zeros on the translated graph have odd multiplicity, since a separable
isogeny is \'etale and the inseparable degree is a power of the odd
characteristic. Pulling back to the product with the unused curve
preserves these multiplicities. Scale a purported solution to have
minimum valuation zero. Reduction forces $v,w$ both to vanish in the
residue field. The term in $u$ then has valuation one while the other
two have valuation at least two. This is impossible.
\end{proof}

\subsection{Arithmetic operations and projectivity}

For each Gaussian unknown take two twist points representing $2aP$
and $2bQ$. Equality of the two coefficients is tested by the pair
$2(P+Q),2(aP+bQ)$. Indeed restriction of the second row to the
graph $Q=-P$ gives $2(a-b)P$. Addition and constants use the group
law on the first coordinate. For multiplication use
\[
                       2(aP+Q),\qquad 2(cP+bQ).
\]
On $Q=-aP$ the second row restricts to $2(c-ba)P$. If $c=ba$
the second row factors through the first. Otherwise its restriction
is surjective, and the joint image has dimension two. By
\eqref{eq:ring} the endomorphisms commute. All variable multiples
in these expressions are values supplied by the twists. The
morphisms defining the tests are fixed.

Finally supply $2f(R)$, $2g'(P)$ by two more twists, with $f:B_s\to E$ and $g':E\to B_s$.
Apply \eqref{conic} to
\begin{equation}\label{degree}
                 2(g'(P)+R),\qquad 2(mP+f(R)).
\end{equation}
On the graph $R=-g'(P)$ the second row restricts to $2([m]-fg')(P)$. Hence the test holds
exactly when $fg'=[m]$, since in that case the second row factors through the first.

To impose \eqref{conic} with coefficient values $[a:b]$ and $[c:d]$
use the homogeneous equation
\[
                       ad\,u^2+bc\,v^2=bd\,w^2 .
\]
At any $F$-point of the twist variables the two values have nonzero
numerators and denominators in $L$, by the choice of $H_J$.
Thus the homogeneous condition introduces no spurious solutions.
To quantify the $L$-point, take the Weil restriction of $\PP^2_L$
to $F$. Over $L$ it is a product of eight conjugate planes with the
semilinear permutation action. Impose all conjugate equations. The
Segre line bundle and its coordinate space descend by finite Galois
descent. Apply the same procedure to equalities of morphisms between
elliptic varieties, which are closed conditions by separatedness.

This produces a projective scheme $Z_s$ over $F$. All defining data
are over $\Q(s,t_1,t_2,t_3)$. The ring operations use integer
constants, so the coefficient field need not contain a choice of $i$.
Spreading out the finitely many maps and their inverse identifications
excludes finitely many characteristics and, in each remaining
characteristic, a proper closed subset of the $s$-line at the generic
$(t_1,t_2,t_3)$. The description of the points holds afresh in
each characteristic by the argument above.

\section{An input prime that survives reduction}\label{sec:prime}

\begin{prop}\label{prop:ideal}
Let $p>5$ be prime and different from the characteristic of $k$.
Suppose $B_s$ is isomorphic to $E/C$ for a subgroup $C\subset E[p]$
of order $p$ with $iC\ne C$. Whenever the projective system above
is defined, we have
\begin{equation}\label{input}
            Z_s(F)\ne\varnothing\quad\Longleftrightarrow\quad p\in\Pset
\end{equation}
in both characteristics.
\end{prop}
\begin{proof}
Let $\alpha:E\to B_s$ be the isogeny. For $f:B_s\to E$ the
endomorphism $f\alpha$ kills $C$. Since it commutes with $i$, it
also kills $iC$. These two distinct lines span $E[p]$, so $f\alpha$
factors through $[p]$. Thus $f\alpha=[p]a$ for some $a\in\OOg$
and $f=a\widehat\alpha$ by surjectivity of $\alpha$. Taking duals
shows that every $g':E\to B_s$ has the form $\alpha b$ for some
$b\in\OOg$. In particular
\begin{equation}\label{eq:ideal}
       \{fg': f\in\Hom(B_s,E),\ g'\in\Hom(E,B_s)\}=p\OOg .
\end{equation}
The circuit forces $m$ to be a positive rational prime. The test
\eqref{degree} now forces $m=p$ because $p\OOg\cap\Z=p\Z$.
Conversely $m=p$ is realized by the isogeny and its dual.
The definition of $\Pset$ and the arithmetic tests give \eqref{input}.
\end{proof}

For every such $p$ there is a line $C$ as required. Otherwise $i$
would act as a scalar $c$ on $E[p]$. Choose an integer representative
with $|c|\le p/2$. Then $i-[c]$ would factor through $[p]$, forcing
its degree $c^2+1$ to be divisible by $p^2$, a contradiction.
In characteristic zero one can compute the quotient and order its
two-torsion to obtain a Legendre parameter $\lambda_p\in\QQ$. This is
effective by division polynomials and the finite subgroup quotient,
or by enumerating isogeny formulas of the prescribed degree and
checking the kernel on $E[p]$.

At any place over a fixed ordinary $q$ different from $p$, good reduction of $E$
identifies its prime-to-$q$ torsion after finite extension with the special torsion and
respects $i$. The quotient by the finite \'etale subgroup has good reduction and
specializes to the same subgroup quotient \cite[Chapters III and VII]{silver}. The
Legendre parameter is a cross-ratio of four distinct branch sections on the quotient
line. The branch sections remain distinct modulo $q$ since 2 is invertible, so this
parameter has reduction away from $0,1,\infty$. These assertions can equally be checked
in a smooth Weierstrass model by the differences of the three distinct roots of its
cubic.

Different primes $p$ give different isomorphism classes of the quotient
curve, even after reduction at the same ordinary prime $q$. In fact
its isomorphism class determines the composition ideal
\eqref{eq:ideal} inside $\End(E)$, which recovers $p$. For any
fixed finite excluded sets of parameters in the two characteristics,
only finitely many input primes can meet either set, even when all
places above $q$ are allowed.

\section{A curve supplying all higher degrees}\label{sec:aux}

Let $t=t_1$ and let $C_t$ be the smooth projective model over $F$ of
\begin{equation}\label{eq:curve}
 z^6=\frac{H(x)}{t},\qquad
 H(x)=\frac{27x^2(x-1)^3}{(x-2)^2(x-3)^3}.
\end{equation}

\begin{lem}\label{lem:curve}
In both characteristics of Section~\ref{sec:twist}, the curve $C_t$
is geometrically integral of genus two and $C_t(F)=\varnothing$.
In characteristic zero, for every $L\ge2$ there is a rational function
$\psi_L(w)$ of degree $L$ such that $C_t$ has a point after the
substitution $t=\psi_L(w)$.
\end{lem}
\begin{proof}
Over algebraically closed constants the curve $C:y^6=H(x)$ is
connected, since the orders $2,3,-2,-3$ of the divisor of $H$ have
greatest common divisor one. At an order $a$ there are
$\gcd(6,|a|)$ points, each of ramification index $6/\gcd(6,|a|)$,
by extracting the sixth root of a local unit in the completed ring.
There is no ramification at infinity. Riemann--Hurwitz gives
\[
          2g(C)-2=-12+2(6-2)+2(6-3)=2 .
\]
The deck group $\mu_6$ has no common fixed point. Each stabilizer has
order one, two or three.

Enlarge $k(t_2,t_3)$ to an algebraic closure $k'$ and adjoin $u^6=t$.
The change $y=uz$ identifies $C_t$ with $C$ over $k'(u)$. A
$k'(t)$-point of $C_t$ would give a $\mu_6$-equivariant rational map
from the $u$-line to $C$. By L\"uroth's theorem it is constant, also
for inseparable maps. Equivariance would give a common fixed point.

In characteristic zero, $t=w^2$ supplies a point above $x=0$ on the
normalization. Indeed $H(x)/x^2$ has value $1/4$ there, so $z^3/x$
has possible residues $\pm1/(2w)$. For $t=w^3$ use $x=1$,
where $H(x)/(x-1)^3$ has value $-27/8$ and $z^2/(x-1)$ can have
residue $-3/(2w)$. In each case the indicated root of the unit
lifts by Hensel's lemma. The remaining equation is Eisenstein of
degree three or two, respectively, so the residue field is unchanged.
Composing with power maps supplies all multiples of two or three.

For $j\ge0$ put $G_j(w)=((w-4)/(w-5))^j$ and use
\[
  t=H(w)G(w)^6,\qquad x=w,\qquad z=1/G(w).
\]
For $G=G_j$ the positive divisor of $t$ has degree $5+6j$.
For $G(w)=G_j(w)\cdot(w-2)/w$ the orders at zero and two change from
$2,-2$ to $-4,4$, giving degree $7+6j$. These two progressions
supply all remaining degrees.
\end{proof}

\subsection{The projective system in quadratic form}

Replace $Z_s$ by $Z_s\amalg C_{t_1}$ before choosing the defining
quadrics. Embed the two schemes in disjoint coordinate subspaces
of a projective space, and impose all mixed coordinate products
as well as the equations of the two schemes. A point lies in exactly
one of the two subspaces. The smooth model of the curve spreads
over the rational function field in $t_1$ after excluding finitely
many characteristics. One may spread its finite morphism to the
line together with its dense chart away from the branch points,
retaining smooth geometric integrality.

Take a Veronese embedding of sufficiently large degree $D_0$.
Multiply each old homogeneous equation by all monomials bringing it
to degree $2D_0$. At a projective point at least one such monomial
is nonzero. These equations become quadrics in the new coordinates,
to which we add the quadratic binomials defining the Veronese image.
After repeating equations if necessary, the resulting system is
\begin{equation}\label{eq:sys}
 P_i(Z;t_1,t_2,t_3,s)=0,\qquad 1\le i\le h,\qquad
                       [Z]\in\PP^{n-1},
\end{equation}
with $h\ge2$ even and $n\ge2$. Clear common denominators to obtain
integral polynomial coefficients, and let $E_0$ bound their total
degree in $t_1,t_2,t_3$. A common denominator remains nonzero in
the function field after finitely many parameter exclusions in each
retained characteristic.

Fix a sufficiently large prime $q\equiv1\bmod4$ satisfying the
arithmetic and spreading requirements. It is now fixed for the rest
of the paper. By Proposition~\ref{prop:ideal} and Lemma~\ref{lem:curve},
for all but finitely many primes $p>5$ distinct from $q$,
\begin{equation}\label{eq:twofields}
 \begin{aligned}
 p\in\Pset
 &\ \Longleftrightarrow\
 \eqref{eq:sys}\text{ has a point at }\lambda_p
          \text{ over }\QQ(t_1,t_2,t_3)\\
 &\ \Longleftrightarrow\
 \eqref{eq:sys}\text{ has a point at }\bar\lambda_p
          \text{ over }\kappa(t_1,t_2,t_3),
 \end{aligned}
\end{equation}
where $\kappa=\overline{\F}_q$ and $\bar\lambda_p$ denotes the
reduction at a place over $q$. The circuit takes values in $\Z[i]$
on both lines of \eqref{eq:twofields}.

\section{The equations in a product of projective spaces}\label{sec:equations}

Put $a=hn$ and $k_0=E_0+4$. Choose $\ell$ sufficiently large and set
\begin{equation}\label{eq:dimensions}
 d=q\ell,\qquad b=d+hk_0+I-1,\qquad \ell\ge hk_0+I+1 .
\end{equation}
Choose $r$ in the interval of $I$ consecutive integers
\[
 b+a+h\le r\le b+a+h+I-1,\qquad a+r-2h\equiv0\pmod I ,
\]
and set $m=a+r-1$. We can arrange, by increasing $\ell$, that
\begin{equation}\label{eq:bounds}
 h+r\le2(b-6),\qquad m>2h,\qquad d+\ell-b-1=\ell-hk_0-I\ge1 .
\end{equation}
Indeed $r-b$ is bounded independently of $\ell$. The last inequality
will give the differential forms used for specialization.

On the affine chart of $\PP^b$ with coordinates $x_0,\ldots,x_{b-1}$ put
\begin{equation}\label{eq:coords}
 t_j=x_j/x_0\ (1\le j\le3),\qquad
 u_1=x_0,\qquad u_i=x_{i+2}/x_0\ (2\le i\le b-5).
\end{equation}
Together with $x_{b-2},x_{b-1}$ these are rational coordinates.
Choose distinct monomials
\[
       B_1,\ldots,B_h,\quad D_1,\ldots,D_r
            \quad\text{from}\quad
       \{u_i,u_1u_i:2\le i\le b-5\}.
\]
There are $2(b-6)$ choices. Arrange $B_{2j}=u_1B_{2j-1}$ with
$B_{2j-1}$ among the $u_i$ for $i\ge2$. All exponent vectors are
distinct modulo two.

The second factor $\PP^m$ has coordinates grouped into $h$ blocks
$Z_\lambda$ of length $n$ and $r$ coordinates $W_1,\ldots,W_r$.
Omitting parameters from $P_i$, put
\begin{equation}\label{eq:quad}
 \begin{aligned}
 A_i&=\sum_{\lambda=1}^h B_\lambda P_i(Z_\lambda)
                                      &&(1\le i\le h),\\
 Q_i&=A_i+u_1^3W_1W_{i+1}             &&(1\le i<h),\\
 Q_h&=A_h+\sum_{\nu=1}^r D_\nu W_\nu^2 .
 \end{aligned}
\end{equation}
Multiply all $Q_i$ by $x_0^{E_0+1}$ and homogenize in the base to
degree $k_0$. The resulting forms $\bar Q_i$ have bidegree $(k_0,2)$.
The multiplier clears the denominators in \eqref{eq:coords}, including
those of the monomials. The term $x_0^{E_0+1}u_1^3$ has degree $E_0+4$.

Take base forms $g,f$ of degrees $\ell,d$ respectively with coefficients
in $\Z[s]$, chosen as in Section~\ref{sec:rigid}. Let $R_i$ have
bidegree $(k_0,2)$ for $i<h$ and $(d+k_0,2)$ for $i=h$, with every
monomial involving at least one $W$ coordinate. Our family is defined by
\begin{equation}\label{eq:family}
 \begin{aligned}
       \bar Q_i+qR_i&=0 &&(1\le i<h),\\
       (g^q-q^q f)\bar Q_h+q^{q+1}R_h&=0 .
 \end{aligned}
\end{equation}
Here $q$ in the coefficients is the fixed rational prime. The powers
$q^q$ and $q^{q+1}$ determine which terms survive on the special
fiber. The $R_i$ will have fixed integer coefficients.

\section{The Fano fibers and their parametrizations}\label{sec:fano}

\begin{prop}\label{prop:fano}
After choosing the $R_i$ and shrinking to a nonempty open
$U\subset\Aff^1_{\Q}$, the fibers of \eqref{eq:family} are smooth
Fano varieties of dimension $N=b+m-h$, Picard rank two and index $I$.
Their generic fibers over $\PP^b$ are smooth geometrically integral
intersections of $h$ quadrics.
\end{prop}
\begin{proof}
First work over an algebraic closure of $\Q(s)$. At a point where
some $W_\nu\ne0$, the variable terms of each equation supply arbitrary
first jets in both projective factors. On a chart $W_\nu=1$ the
monomials $W_\nu$ times each second-factor coordinate supply all
constant and linear fiber terms. The positive base degree gives
all affine first jets in the base as well. For the first $j$ equations
the incidence of a singular common zero at a fixed point thus has
codimension
\[
                     j+(b+m-j+1)=b+m+1 .
\]
On $W=0$ the mixed terms make the matrix of derivatives in the $W$
variables arbitrary. Failure of row rank $j$ costs
$r-j+1>b+a-1=\dim\{W=0\}$ conditions. The bad incidences have
nondense projections for every $1\le j\le h$. Over the generic
point of the base the same argument, using only fiber derivatives,
gives smoothness of the quadratic intersection. Integer tuples are
Zariski dense in the coefficient space, so one tuple meets all these
open conditions.

Properness excludes the bad parameters for the total intersections
after shrinking $U$. For the quadratic fibers retain an open in
the product of the parameter line and the base meeting each remaining
base at its generic point. The Jacobian condition gives a smooth
projective family. The intersections are nonempty over every base
point by the projective dimension theorem. In the generic quadratic
intersection two components of dimension $m-h$ would meet because
$m>2h$, contradicting smoothness. This proves geometric integrality
of that intersection.

Over $\C$ the successive cuts are ample smooth divisors of dimension
at least three. Weak Lefschetz gives connectedness and identifies
integral second cohomology with that of the ambient product.
Smoothness and connectedness give integrality. The exponential
sequence and the vanishing of $H^1(\cO)$ and $H^2(\cO)$ by Lefschetz
and Hodge theory give
$\Pic(X_s)=\Z[\cO(1,0)]\oplus\Z[\cO(0,1)]$.
By adjunction,
\begin{equation}\label{eq:index}
 -K_{X_s}=\cO(b+1-d-hk_0,m+1-2h)|_{X_s}
         =\cO(I,a+r-2h)|_{X_s}.
\end{equation}
Both coefficients are positive and their greatest common divisor is
$I$. This proves ampleness and the exact Fano index.
\end{proof}

\begin{lem}\label{lem:plane}
Over any extension of the function field of $\PP^b$ in characteristic
zero, a point of \eqref{eq:sys} gives a rational parametrization of
the generic quadratic fiber by a birational map.
\end{lem}
\begin{proof}
A nonzero solution $Z$ gives the linear $(h-1)$-plane
\[
                Z_\lambda=c_\lambda Z,\qquad W=0 .
\]
All $R_i$ vanish there. In coordinates along the plane and a complement
the equations are $L(y)c+C(y)=0$ with $L$ a square $h\times h$
matrix of linear forms. Smoothness at $[c:0]$ means that
$y\mapsto L(y)c$ has rank $h$ for every $c\ne0$. If the complementary
vector space has dimension $D$, the incidence of $([c],y)$ with
$L(y)c=0$ has dimension $(h-1)+D-h=D-1$. Thus $L(y)$ is generically
invertible and projection is inverted by $c=-L(y)^{-1}C(y)$.
\end{proof}

For an algebraically closed coefficient field $k$ of characteristic
zero, a solution over $k(t_1,t_2,t_3)$ therefore makes $X_s$ rational,
since the base is rational. For each $L\ge2$ replace $t_1$ by
$\psi_L(w)$ from Lemma~\ref{lem:curve} and leave the other independent
base coordinates unchanged. The extended base field is purely
transcendental over $k$ and has degree $L$ over $k(\PP^b)$.
The curve summand of \eqref{eq:sys} gives a point there. Geometric
integrality of the generic quadratic fiber makes its function field
linearly disjoint from this finite extension. Its composite is thus
purely transcendental over $k$ by Lemma~\ref{lem:plane} and has degree
exactly $L$ over $k(X_s)$. This is a parametrization of degree $L$.
The open $U$ chosen above works simultaneously for every $L$.

As a consequence every complex fiber $X$ has an integral decomposition
of the diagonal. Indeed a degree-$L$ parametrization gives
$L[\eta_X]=L[z_L]$ in $\CH_0(X_{\C(X)})$ for a constant point $z_L$.
To see this, connect a generic preimage and a constant point in the
domain of definition by a line over the extension field. Properness
extends the map along the line, and pushforward from that field gives
the equality. Subtracting the relations for degrees three and two gives
$[\eta_X]=[3z_3-2z_2]$. Spreading out and applying localization gives
a decomposition with the remaining term supported over a proper closed
subset of the first factor \cite[\S7]{sch}.

\section{An inseparable cover with a rigid generic point}\label{sec:rigid}

We now choose $g$ and $f$. In this section work over
$\kappa=\overline{\F}_q$ and use the same letters for the reductions.
The construction uses the differential forms on inseparable covers
introduced by Koll\'ar \cite[Chap.~V, \S5]{kollar}. Compare the
degeneration in \cite[\S2]{totaro} and the local calculation of
Okada \cite[\S3 and Proposition~4.1]{okada}.

\subsection{Choosing the forms over the parameter line}

We require the following for all but finitely many values of the
reduced parameter.
\begin{enumerate}
\item $G=(g=0)\subset\PP^b$ is smooth and contains the origin of
the affine chart of \eqref{eq:coords}.
\item The two gradients of $g,f$ in the directions
$x_{b-2},x_{b-1}$ are linearly independent at the origin.
\item The critical points of $f|_G$ as a section of $\cO_G(\ell)^q$
are nondegenerate.
\end{enumerate}
In the last condition, local differentials in two frames differ by
a unit because derivatives of $q$-th powers vanish. Nondegeneracy of
the Hessian at a critical point is therefore intrinsic.

Consider the affine space of coefficient tuples with $g(0)=0$.
For $\ell\ge2$ the forms vanishing at the origin supply arbitrary
first jets elsewhere, and a nonzero gradient at the origin is an
open condition. For a fixed smooth $G$, degree-$d$ forms give
arbitrary second jets at every point of $G$. Since $q$ is odd,
requiring zero differential along $G$ and singular Hessian has
codimension $\dim G+1$ at a fixed point. The incidence count and
properness of $G$ give a nonempty open of good coefficients. The
second condition is an additional nonempty open by the freedom of
the first jets at the origin. Thus the three conditions hold on
a nonempty open defined over $\F_q$.

There need not be a suitable constant tuple over the prime field.
Choose a nonzero polynomial over $\F_q$ whose principal open is
contained in this good open. Take an integer $M$ larger than every
exponent of every individual variable in the polynomial and put
$s^{M^j}$ in the $j$-th free coefficient slot, starting with $j=0$.
Distinct monomials yield distinct exponents by base-$M$ expansion.
The resulting polynomial in $s$ is nonzero. Lift the substitutions
to $\Z[s]$. This fixes the promised forms for \eqref{eq:family}
and excludes only finitely many residue parameters.

\subsection{Extension of differential forms}

Set $n_G=b-1$. Inside the total space of $\cO_G(\ell)$ take the
finite cover
\begin{equation}\label{eq:cover}
                  \pi:D\longrightarrow G,\qquad y^q=f|_G .
\end{equation}
It is integral of dimension $n_G$ since $df|_G$ is generically
nonzero and $q$ is prime. The extension of function fields is purely
inseparable. Its singularities lie over the isolated critical points.

\begin{lem}\label{lem:forms}
There is a smooth proper resolution $\widetilde D\to D$ such that,
writing $\widetilde\pi:\widetilde D\to G$ for the composite, there
is an injection
\begin{equation}\label{eq:forms}
 \widetilde\pi^*\cO_G(d+\ell-b-1)
                       \lhook\joinrel\longrightarrow
 \Omega_{\widetilde D}^{n_G-1}.
\end{equation}
Ratios of the forms obtained from global sections on $G$ generate
$\kappa(G)$ inside $\kappa(D)$.
\end{lem}
\begin{proof}
Away from the critical points, the differential of $f$ gives an
injection $\cO_G(-d)\to\Omega_G^1$ with locally free cokernel.
The local equation $y^q=f$ implies that the pullback of this
cokernel injects into $\Omega_D^1$. Taking the determinant and
using adjunction gives the pullback of
\[
              \omega_G\otimes\cO_G(d)=\cO_G(d+\ell-b-1).
\]
In local parameters $X_1,\ldots,X_{n_G}$, where the last partial
derivative is nonzero, the corresponding generator is, up to sign,
\[
       \frac{dX_1\wedge\cdots\wedge dX_{n_G-1}}
                         {\partial f/\partial X_{n_G}} .
\]

We check extension over the exceptional divisors explicitly. At a
critical point, translate $y$ by the unique root over the point.
In completed local coordinates the equation becomes
\[
                         y^q=X_1^2+\cdots+X_{n_G}^2 .
\]
Indeed one diagonalizes the nondegenerate quadratic part and, at
each order $j\ge3$, writes the homogeneous error as a sum of $2X_i$
times forms of degree $j-1$. The corresponding changes of parameters
converge formally with invertible Jacobian. Translation in $y$ has no
mixed terms in characteristic $q$. In these coordinates the displayed
generator has denominator $X_{n_G}$ up to a unit.

Blow up the origin and then the successive singular points. After
$a$ steps the $y$-chart has
\[
 X_i=y^a U_i,\qquad y^{q-2a}=\sum_{i=1}^{n_G}U_i^2 .
\]
At each step the tangent cone is a cone over a smooth irreducible
quadric, since $n_G\ge3$. The strict transform is smooth away from
the vertex on the new exceptional divisor. The only possible next
singularity is that vertex in the $y$-chart. The process stops at
$a=(q-1)/2$ with exponent one.

At the generic point of the $a$-th exceptional divisor, $U_{n_G}$
is a unit and $y$ is a uniformizer. At most one factor in the
wedge numerator can contribute a $dy$. The order of the generator
is therefore at least
\[
                 a(n_G-1)-1-a=a(n_G-2)-1\ge0 .
\]
These computations in completed coordinates give the exceptional
orders on the actual blowups, since blowup commutes with flat
completion at the center and the exceptional fiber is unchanged.
There are no other possible pole divisors. On the smooth resolution,
regularity in codimension one gives extension everywhere. This is
also the odd-characteristic case of \cite[Proposition~4.1]{okada}.

By \eqref{eq:bounds} the line bundle on $G$ in \eqref{eq:forms}
is very ample. The injection preserves the ratios of its sections,
which therefore generate $\kappa(G)$.
\end{proof}

\begin{lem}\label{lem:fixed}
Let $F_0=\kappa(D)$ and let $\eta\in D(F_0)$ be induced by the
identity of $F_0$. A morphism $\PP^1_{F_0}\to D_{F_0}$ taking an
$F_0$-rational parameter to $\eta$ is constant at $\eta$.
\end{lem}
\begin{proof}
Move the marked parameter to zero. The curve meets the smooth locus
at the marked point, so its lift to $\widetilde D$ extends over
the whole line by properness. Spread it to a rational map
\[
           \Phi:\widetilde D\times\PP^1\dashrightarrow\widetilde D
\]
restricting to the identity at the generic point of the zero slice.
The pullback of a regular $(n_G-1)$-form is regular in codimension
one by properness of the target and thus everywhere on the smooth
source. By the product decomposition of differentials and
$H^0(\PP^1,\Omega^1)=0$, each such form on the product is pulled
back from the first factor. Restriction at zero shows
$\Phi^*\omega=\operatorname{pr}_1^*\omega$ for every such $\omega$.

Taking ratios in Lemma~\ref{lem:forms} gives equality of the two
field maps on $\kappa(G)$. They agree also on $\kappa(D)$ because
$q$-th roots are unique in a field of characteristic $q$. Thus
$\Phi$ equals the first projection as a rational map, which gives
the assertion on the generic line.
\end{proof}

\section{Specialization of rational chains}\label{sec:chain}

We record the field of definition of the junctions in a specialized
chain. It matters here because the auxiliary curve acquires points
over many finite extensions.

\begin{lem}\label{lem:chain}
Let $A$ be a discrete valuation ring with fraction field $K$ and
residue field $L$. Let $\mathfrak X$ be proper over $A$. If two
$K$-points of the generic fiber are $R$-equivalent, their specializations
are joined in the reduced special fiber by a chain of projective
lines mapped over $L$ with $L$-rational junctions.
\end{lem}
\begin{proof}
It suffices to treat a single morphism $\PP^1_K\to\mathfrak X_K$
with two marked points. The rational map from the regular Noetherian
surface $\PP^1_A$ is defined on the entire generic fiber. Elimination
of indeterminacy \cite[Lemma~54.4.3]{stacks} gives a morphism after
finitely many blowups at closed points over the special fiber.
The two marked sections lift by properness, and their images have
the prescribed specializations by separatedness.

Start with the special line $\PP^1_L$. Blowing up a rational smooth
point of the reduced fiber adds an exceptional line at a rational
junction. Blowing up a rational crossing subdivides the corresponding
edge into two edges with rational junctions. The strict transforms
of the regular components are unchanged as curves. A center with
residue field strictly larger than $L$ cannot be a rational junction,
and no point above it can subsequently have residue field $L$.
Thus the connected tree of rational components and rational junctions
contains both section endpoints. Mapping the path between them to
$\mathfrak X$ gives the desired chain, irrespective of multiplicities.
For a chain on the generic fiber concatenate these specializations.
Properness and separatedness identify the shared endpoints.
\end{proof}

\begin{lem}\label{lem:generic}
Let $X$ be smooth, projective and geometrically integral over an
algebraically closed field $k$ of characteristic zero. Then $X$ is
universally $R$-trivial precisely when its generic point is
$R$-equivalent over $k(X)$ to a point of $X(k)$.
\end{lem}
\begin{proof}
Only sufficiency requires proof. Spread the chain from the generic
point to a constant point over a nonempty open $X^\circ\subset X$.
All maps from the lines, both marked parameters and the junction
identities are finite presentation data. After shrinking, any point
of $X^\circ$ over any extension is connected to the same constant
point.

Given an extension $L/k$ and $x\in X(L)$, lift $x$ to an $L[[t]]$-point
with generic value in $X^\circ$. Indeed take an \'etale chart at $x$
to affine space. The product of the prescribed residue classes is
Zariski dense over $L((t))$, and the closure of the image of the
excluded locus has smaller dimension by quasi-finiteness. Choose
coordinates outside this closure and lift by Hensel's lemma.
Apply Lemma~\ref{lem:chain} to the constant model over $L[[t]]$.
This connects $x$ to the constant point over $L$.
\end{proof}

For a retract rational variety, two points in the retraction open
are joined by mapping the line between their affine images back by
the retraction. Properness extends this map across any missing
parameters. Apply Lemma~\ref{lem:generic} to the generic point and
a constant point of the open to finish \eqref{eq:ladder}.

\section{The two charts of the degeneration}\label{sec:model}

Choose an input $s=\lambda_p$ satisfying the requirements in
characteristic zero and after reduction at a place above $q$.
Let $A$ be a complete discrete valuation ring of mixed characteristic
with residue field $\kappa$, containing the chosen coefficients.
One may complete a number field of definition at the chosen place
and then complete its maximal unramified extension. The integer $q$
need not be a uniformizer.

\subsection{A proper model}

Blow up $\PP^b_A$ in the ideal locally generated by $q,g$.
In its product with $\PP^m_A$ retain the first $h-1$ equations of
\eqref{eq:family} and divide the last equation by the common exceptional
factor of order $q$. In local trivializations the two charts are
\begin{equation}\label{eq:charts}
 \begin{array}{rll}
   g=qy &\colon& (y^q-f)\bar Q_h+qR_h=0,\\[2pt]
   q=vg &\colon& (1-v^q f)\bar Q_h+qv^q R_h=0 .
 \end{array}
\end{equation}
The pair $q,g$ is a regular sequence along the center. Indeed,
filtering $A/qA$ by powers of a uniformizer shows that multiplication
by $g$ is injective modulo $q$, since its reduction is a nonzero
polynomial on the residue chart. Thus these are the blowup charts
even in the ramified case. The equations agree on the overlap
$vy=1$, and $y$ transforms as a coordinate of $\cO(\ell)$.
They define a proper model $\mathfrak X$ with the prescribed
generic fiber. We use smoothness only at the two points specified
below.

In the special fiber let $H$ be the locus over $D$ in the first
chart defined by $\bar Q_i=0$ for $i<h$. It is closed in the whole
special fiber because $D$ is finite over $G$ and the second
projective factor is proper. Put $J=\{\bar Q_h=0\}$ in that fiber.
As closed sets we have
\begin{equation}\label{eq:union}
                    \mathfrak X_{\kappa}=H\cup J.
\end{equation}
In the first chart this follows from the factored equation. In the
second chart, a point outside $J$ satisfies $1=v^q f$ and therefore
$v\ne0$. It belongs to the first chart and lies on $H$. In particular
a chain leaving $H$ through the boundary of the first chart must
meet $J$.

\subsection{Two points over the exact residue field}

Over $\eta\in D(F_0)$ take
\begin{equation}\label{eq:points}
          Z_\lambda=0\ \text{for all }\lambda,\qquad
          W_1=1,\qquad W_\nu=0\quad(\nu>1).
\end{equation}
This gives a point $P_\eta\in H(F_0)$. To verify the smoothness
conditions, consider the point of $D$ over the affine origin, with
$y=y_*$ satisfying $y_*^q=f(0)$. Independence of $dg,df$ in the two
unused coordinate directions makes
\begin{equation}\label{eq:parameters}
                x_0,\ldots,x_{b-3},\quad y-y_*
\end{equation}
regular parameters there. In particular the base functions entering
\eqref{eq:coords} are algebraically independent in $\kappa(D)$.
At $P_\eta$ the first $h-1$ equations have independent derivatives
in $W_2,\ldots,W_h$, each with coefficient $x_0^{E_0+1}u_1^3$.
The last coefficient is
$\bar Q_h=x_0^{E_0+1}D_1\ne0$. The remaining two rows of the
Jacobian in the finite chart come from $g$ and $y^q-f$, the latter
multiplied by $\bar Q_h$. They are independent in
$x_{b-2},x_{b-1}$ by the open condition verified at the origin.
The relative Jacobian criterion proves smoothness of $\mathfrak X$
over $A$ at $P_\eta$. Choose also a constant point of $D(\kappa)$
in this good open and use \eqref{eq:points} again to obtain $P_c$.
Both points belong to $H\setminus J$, but their images in $D$ differ.

\begin{prop}\label{prop:cross}
If $X_{\lambda_p}$ is universally $R$-trivial over $\C$, then
$Q_1=\cdots=Q_h=0$ at the reduced parameter has a projective
solution over $F_0=\kappa(D)$.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:generic} there is a chain from the generic point
to a constant point. Spread it over a nonempty open of the complex
fiber. These data descend to $\QQ$ by finite presentation. More
explicitly, spread the open, the line morphisms, the constant
point and the junction identities over a finitely generated
$\QQ$-algebra. Shrink to retain nonemptiness and all identities
and take a closed point. The resulting finite data are defined
over a number field. We may extend the chosen place to this field
before forming $A$, keeping the same algebraically closed residue
field.

Extend $A$ to a complete discrete valuation ring $A'$ with residue
field $F_0$. To do this take a separating transcendence basis of
$F_0/\kappa$, localize the corresponding polynomial extension at
the ideal of the uniformizer and complete. Lift the remaining finite
separable residue extension by an unramified extension.
The two points $P_\eta,P_c$ lift to sections over $A'$ whose generic
values belong to the spread open. Use smoothness and the same
\'etale-chart and residue-class argument as in Lemma~\ref{lem:generic}.
The generic values are joined by a chain through the common constant
point. Lemma~\ref{lem:chain} specializes this chain over $F_0$ itself.

Each line has irreducible image and thus lies in $H$ or $J$ by
\eqref{eq:union}. Starting at $P_\eta$, every successive line in
$H$ projects to the constant value $\eta$ on $D$, by
Lemma~\ref{lem:fixed} applied at the marked rational junction.
Since $P_c$ has different projection, some line must leave $H$.
At the first transition to a line not contained in $H$ we obtain
a point of $(H\cap J)(F_0)$ over $\eta$. There all $h$ forms
$\bar Q_i$ vanish. Since $x_0\ne0$ at $\eta$, division by
$x_0^{E_0+1}$ gives all the original equations \eqref{eq:quad}.
\end{proof}

\section{Recovering the input prime}\label{sec:conclusion}

\subsection{The valuation}

Blow up the smooth point of $D$ in \eqref{eq:parameters}. The
exceptional valuation in the $x_0$-chart has residue field purely
transcendental over $\kappa$ on
\[
         t_1,t_2,t_3,\quad u_2,\ldots,u_{b-5},\quad
                       (y-y_*)/x_0 .
\]
Take successively the coordinate valuations of $u_2,\ldots,u_{b-5}$
and finally of $(y-y_*)/x_0$ in the successive residue fields. The
composite $\nu$ on $F_0$ has lexicographically ordered group
$\Z^{b-4}$ with $\nu(u_i)=e_i$ for $1\le i\le b-5$. Here the $e_i$
are the first standard basis vectors. Its residue field is
$F=\kappa(t_1,t_2,t_3)$ and it is trivial on this copy of $F$.

Take a tuple representing the solution of Proposition~\ref{prop:cross}.
Let $c$ be the least valuation of all its coordinates, with
$\nu(0)=+\infty$. Among the finite entries in
\begin{equation}\label{eq:min}
       \nu(B_\lambda)+2\min_j\nu(Z_{\lambda,j}),\qquad
       \nu(D_\mu)+2\nu(W_\mu)
\end{equation}
there is a unique minimum $M$. Indeed the monomial values are
pairwise distinct modulo twice the value group. Each label has value
between zero and the vector of ones. Thus
\[
 M\le 2c+(1,\ldots,1)<2c+(3,0,\ldots,0)
                       \le\nu(u_1^3 W_1W_{i+1}).
\]
All nonzero coefficients of the reduced $P_i$ are valuation units.

If a $W$ coordinate minimizes \eqref{eq:min}, its square term in
$Q_h$ cannot cancel. Otherwise a block $\lambda$ minimizes.
Choose $j$ realizing the minimum in that block and divide every
$Q_i$ by $B_\lambda Z_{\lambda,j}^2$. On reduction the other blocks,
the $W$ squares and the mixed terms disappear. The common residue
vector of $Z_\lambda/Z_{\lambda,j}$ has one coordinate equal to one
and satisfies all $P_i=0$. Applying \eqref{eq:twofields} gives
\begin{equation}\label{eq:negative}
  X_{\lambda_p}\text{ universally }R\text{-trivial over }\C
                     \quad\Longrightarrow\quad p\in\Pset .
\end{equation}
The field in Proposition~\ref{prop:cross} is crucial here. A finite
extension could change the parity classes in \eqref{eq:min} or give
a point on the auxiliary curve.

\subsection{The algorithmic conclusions}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $I$ and all data of the construction, including $q$, before
choosing any program. For a program $e$ run through the primes
$p=p(e,j)$, skipping $q$. Compute $\lambda_p$, choose a place above
$q$, and test membership in the chosen characteristic-zero and
residue opens. These tests are effective over number fields and
finite fields. The opens can be fixed by finitely many polynomials
once and for all. The noncollision statement of
Section~\ref{sec:prime} ensures that only finitely many candidates
fail. Thus the search terminates independently of the behavior of
the program. Set $s_e=\lambda_p$ for the first allowed prime.

If $e$ halts, then $p\in\Pset$ and \eqref{eq:twofields} gives a
point of \eqref{eq:sys} in characteristic zero.
Lemma~\ref{lem:plane} makes $X_{s_e}$ rational over $\QQ$. If the
complex fiber is universally $R$-trivial, \eqref{eq:negative} implies
$p\in\Pset$, so $e$ halts. Together with \eqref{eq:ladder} this proves
hardness for all four predicates.

For the upper bounds, enumerate rational maps and inverse maps over
$\QQ$ and verify their identities on dense opens by exact polynomial
arithmetic. For stable rationality also enumerate the number of
adjoined coordinates. For retract rationality enumerate the two
morphisms on open charts and require their composite to be the
identity on a nonempty open. Elimination checks domains and
nonemptiness. For universal $R$-triviality use Lemma~\ref{lem:generic}.
Enumerate constant points and finite chains over the function field
with marked endpoints at zero and infinity. Each morphism of a line
is given by a tuple of homogeneous binary forms of the same degree
without a common geometric zero. This condition, the defining
equations and the junction identities are all effective in the
function field. The same finite-presentation argument as in
Proposition~\ref{prop:cross} shows that existence over $\C$ is
equivalent to existence over $\QQ$ in each case.

Proposition~\ref{prop:fano} and Section~\ref{sec:fano} give the
geometric assertions and all parametrization degrees $L\ge2$.
The smooth proper map over the connected curve $U(\C)$ has
diffeomorphic fibers by Ehresmann's theorem.
\end{proof}

\begin{cor}
Both possible sets of parametrization degrees occur on Zariski
dense subsets of $U$. The four decision problems remain computably
enumerable complete on every smaller nonempty open defined over $\Q$.
\end{cor}
\begin{proof}
Fix one halting and one nonhalting program. Each gives infinitely
many distinct primes, of which only finitely many are excluded.
Their parameters are distinct by \eqref{eq:ideal}. Removing any
further finite set preserves the reduction.
\end{proof}

\end{document}